\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ii}{\mathrm i}
\newcommand{\vt}{\nu_2}
\newcommand{\vp}{\nu_\pi}
\newcommand{\ps}{\Psi}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\hypersetup{pdftitle={Five step types suffice for Erdos Problem 193},
  pdfauthor={Chunqing Liu and Chuyu Liu},
  pdfkeywords={Erdos Problem 193; lattice walks; collinear triples; Gaussian integers;
    Abelian squares; Lean formalization}}
\title[Five step types for Erd\H{o}s Problem 193]
  {Five step types suffice for Erd\H{o}s Problem 193}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{}
\begin{document}
\begin{abstract}
We construct an injective infinite walk in \(\ZZ^3\) using exactly five fixed
nonzero increments and having no collinear triple. We also verify the
classical obstruction for at most three increments. Thus the minimum number
of step types is either four or five. The construction expands a
Gaussian-integer walk into fixed blocks on five symbols. Two integer tags
separate cuts with different local data, while a valuation argument handles
repeated tags. The argument covers unequal gaps between the three times.
Both bounds have a machine-checked Lean~4 proof.
\end{abstract}
\maketitle



\section{The minimum step-count problem}

For a sequence of distinct vertices \(P_0,P_1,\ldots\in\ZZ^3\), let its
\emph{step set} be \(\{P_{\ell+1}-P_\ell:\ell\in\NN\}\), with
\(\NN=\{0,1,\ldots\}\). We minimize its cardinality over infinite walks
with a finite step set and no three collinear vertices. Denote this minimum
by \(s_*\). Collinearity refers to the ordinary real affine space; in
particular the three times need not be equally spaced.

Gerver and Ramsey~\cite{GR} asked the existence question later catalogued
as Erd\H{o}s Problem~193~\cite{EP}; they also treated the planar case and
the obstruction for three steps. Cambie and Kalviainen~\cite{CK}
gave a sixteen-vector construction in \(\ZZ^3\), answering the
existence question. Cambie, Kalviainen and Shallit~\cite{CKS} study
the distinct standard-basis variant and prove that six standard basis
steps in \(\NN^6\) suffice; their auxiliary six-step walk lies in
\(\mathbb C^2\times\mathbb R\). We use their binary Gaussian recursion.
Our construction compresses the increments into a fixed set of five
vectors in \(\ZZ^3\), with local data that protect every cut inside each
block, not just the block boundaries.

\begin{theorem}\label{thm:main}
There is an injective infinite walk from the origin in \(\ZZ^3\) whose
actual step set consists of five vectors and whose vertices have no
collinear triple. No such walk can use at most three vectors. Consequently
\(4\le s_*\le5\). Whether four vectors suffice is not decided here.
\end{theorem}

\section{A five-symbol block walk}

For the binary bits \(b_h(n)\) of \(n\), put
\[
s_n=\sum_{h\ge0}(-1)^h b_h(n)\pmod 4,\qquad
u_n=\ii^{s_n},\qquad z_n=\sum_{j<n}u_j.
\]
We always identify a residue with its representative in \(\{0,1,2,3\}\).
Adding one to \(n\) changes the alternating bit sum by \(1\) or \(-2\),
according to whether the number of trailing ones is even or odd.
The eight possible ordered pairs \((s_n,s_{n+1})\) therefore index the
eight words \(w_{st}\) in Appendix~\ref{sec:blocks}. In time order
concatenate \(w_{s_n,s_{n+1}}\) for \(n=0,1,\ldots\).

Let \(\ps(w)\) be the column of letter counts in the order \(0,1,2,3,4\).
For the count column \(C\) of the portion already traversed, define
\[
 B=\begin{pmatrix}
22&118&-27&-17&-80\\
8&-127&-45&72&71\\
28&-99&-86&93&45
\end{pmatrix},\qquad
 K=\begin{pmatrix}66&6&-153&109&-35\\-10&-350&-49&144&211\end{pmatrix}.
\]
Take \((A,X,Y)^{\mathsf T}=BC\), \(T=(a,b)^{\mathsf T}=KC\), and
\(U(T)=a+66b\). The current point is \((H,\Re Z,\Im Z)\), where
\begin{equation}\label{eq:coordinates}
H=2^{42}A+U(T),\qquad Z=2^{26}(X+\ii Y)+b.
\end{equation}
This map is linear in \(C\). Its five steps are the images of the
coordinate vectors; for clarity they are listed below.
\[
\begin{array}{c@{\qquad}r@{\quad}r@{\quad}r}
\toprule
\text{symbol}& H & \Re Z & \Im Z\\
\midrule
0 & 96757023243694  & 536870902   & 1879048192\\
1 & 518969488287178 & -8522826078 & -6643777536\\
2 & -118747255803195& -3019898929 & -5771362304\\
3 & -74766790679155 & 4831838352  & 6241124352\\
4 & -351843720874429& 4764729555  & 3019898880\\
\bottomrule
\end{array}
\]
They are distinct, nonzero, and all occur in the initial word
\code{43032421}.

A cut is given uniquely by \((n,j)\), where \(n\) full blocks precede a
prefix of length \(0\le j<|w_{st}|\), for \((s,t)=(s_n,s_{n+1})\).
With \(M_{st}=\ps(w_{st})\) and \(D_s=(1,\Re\ii^s,\Im\ii^s)^{\mathsf T}\),
direct counts in the eight words give
\begin{equation}\label{eq:counts}
 BM_{st}=D_s+f_t-f_s,\qquad KM_{st}=d_t-d_s
\end{equation}
for the following columns, displayed as tuples:
\[
\begin{array}{c@{\qquad}r@{\qquad}r}
\toprule
s& f_s & d_s\\
\midrule
0 & (0,0,0)&(0,0)\\
1 & (-928,2247,2611)&(2510,4930)\\
2 & (768,418,1182)&(2589,-107)\\
3 & (-1439,1777,1542)&(395,4667)\\
\bottomrule
\end{array}
\]
Writing \(q=\ps(w_{st}[0:j))\) for the count column of the first
\(j\) letters, telescoping gives
\begin{equation}\label{eq:cut}
 BC=(n,\Re z_n,\Im z_n)^{\mathsf T}+f_s+Bq,\qquad T=d_s+Kq.
\end{equation}
The first term in the first identity carries the unbounded motion. The
tag \(T\) identifies the corrections at the cut.

\section{Two separation tests}

\paragraph{The finite tags.}
List the half-open cut types \((s,t,j)\) in the eight words, identifying
the two empty prefixes with the same starting state. There are \(1024\)
types. Their tags have pairwise distinct residues \(U(T)\bmod 2^{16}\).
In particular equality of two tags forces the same \(s\) and the same
\(f_s+Bq\). Moreover, for any three distinct tags \(T_0,T_1,T_2\),
\begin{equation}\label{eq:tag}
\det(T_1-T_0,T_2-T_0)\not\equiv0\pmod{2^{26}}.
\end{equation}
Here are the finite checks, stated so that they can be reproduced from
the appendix. For each tag \((a,b)\), form all the slopes
\((b'-b)/(U(T')-U(T))\) to tags later in the list. Test distinctness in
each row by cross multiplication after sorting slopes with positive
denominators. The \(522{,}753\) adjacent comparisons exclude all
\(\binom{1024}{3}=178{,}433{,}024\) zero determinants, by using the
row of the first tag in the triple. The tag ranges are
\(-728\le a\le2790\), \(-2296\le b\le5720\).
Thus each determinant has absolute value at most
\(2(3518)(8016)=56{,}400{,}576<2^{26}\).
The change from \((a,b)\) to \((U,b)\) has determinant one, which proves
the residue claim \eqref{eq:tag}. The fixed archive~\cite{archive}
contains this exact integer check, its Lean certificate, and instructions
for replaying it.

\paragraph{Repeated tags.}
Write \(\vp(w)=\vt(w\overline{w})\) for \(w\in\QQ(\ii)\), with
\(\vt\) extended to the rationals and \(\vp(0)=+\infty\).
The Gaussian recursion of~\cite[\S 3]{CKS} is obtained by pairing even
and odd positions:
\begin{equation}\label{eq:gauss}
 s_{2m+\epsilon}=\epsilon-s_m\pmod4,\qquad
 z_{2m+\epsilon}=(1+\ii)\overline{z_m}+\epsilon\overline{u_m}
 \quad(\epsilon\in\{0,1\}).
\end{equation}
If \(s_n=s_m\) and \(n\ne m\), then
\begin{equation}\label{eq:valuation}
 \vp(z_n-z_m)=\vt(n-m).
\end{equation}
Indeed, whenever \(n-m\) is even, the indices share their lowest bit.
The shortened indices again have the same state; hence the corrections
in \eqref{eq:gauss} cancel, and removing the common bit divides the
squared norm by two. Iterate until the gap is odd. At that stage
the Gaussian displacement is a sum, up to sign, of an odd number
of Gaussian units. Its two coordinates sum to an odd number, so its
squared norm is odd, giving \eqref{eq:valuation}.

\section{All triples of times}

First, no two distinct cuts have the same height \(H\).
For different tags this follows from their distinct \(U\)-residues,
and for equal tags it follows from \(\Delta H=2^{42}\Delta n\)
with \(\Delta n\ne0\). The latter holds because two equal tags in the
same block would give exactly the same half-open cut. Thus the walk
is injective, and a chord has a well-defined complex slope
\(\sigma=\Delta Z/\Delta H\).

For equal tags, all local corrections in \eqref{eq:cut} cancel.
With \(e=\vt(\Delta n)\), equations \eqref{eq:coordinates}
and \eqref{eq:valuation} give
\[
 \vp(\sigma)=52+e-2(42+e)=-32-e.
\]
For distinct tags, \(\vt(\Delta H)=\vt(\Delta U)\le15\), and
\(\Delta Z\in\ZZ[\ii]\), so \(\vp(\sigma)\ge-30\), including the
case of zero slope. Now suppose three distinct cuts are collinear.
All three chord slopes would have to be equal.
\begin{enumerate}
\item If all tags agree, the same-tag formula would force the three
nonzero gaps in block index to have identical valuations. In block
order, the largest gap is the sum of the other two. The sum of two
integers of the same finite \(2\)-adic valuation has higher valuation,
a contradiction.
\item If exactly two tags agree, the equal-tag and distinct-tag slopes
have disjoint valuation ranges, a contradiction.
\item If all tags differ, projecting to \((H,\Re Z)\) and reducing
modulo \(2^{26}\) gives \((U(T),b)\). The determinant of the two
projected differences is nonzero by \eqref{eq:tag}, a contradiction.
\end{enumerate}
The upper bound therefore concerns every triple of times in a single
infinite walk, not merely triples of equally spaced times or a family
of finite approximations.

For the lower bound, the classical three-symbol obstruction~\cite{GR}
has a short finite check. Extend each ternary word with no Abelian
square by one letter, discarding every extension that ends in two
nonempty blocks of equal length with equal counts. The numbers of
survivors at lengths \(1,\ldots,8\) are
\[
   3,\;6,\;12,\;18,\;30,\;30,\;18,\;0.
\]
Thus the first eight steps of any walk using at most three types have
two adjacent blocks with identical count columns. Their displacements
are equal. In an injective walk this gives three distinct collinear
vertices, proving the lower bound in Theorem~\ref{thm:main}.

\paragraph{Formal proof.}
The frozen Lean~4.36.0 archive~\cite{archive} contains machine-checked
proofs of both bounds. Its companion statement gives real affine
collinearity and the exact increment set. The archive includes
the pinned toolchain, source hashes, and a Lean kernel-replay record.
The finite certificate is not a search bound on the number of steps
in the infinite walk.

\appendix
\section{The eight blocks}\label{sec:blocks}
Read each row as one word; the two printed lines are consecutive parts
of that word. Printed line breaks are not symbols.
\begin{center}
\small
\begin{tabular}{@{}c@{\quad}l@{}}
\toprule
$(s,t)$ & Word \(w_{st}\)\\
\midrule
$01$ & \code{4303242143414014342134303204034041030430323430434131030403024}\\
 & \code{303430140434042030201034323430434241431321413031230343014201}\\[2pt]
$12$ & \code{410131401412131431041420242321423403010412131024213430321241213}\\
 & \code{141031431234143424314041424143142131032143141210134103102303101}\\[2pt]
$23$ & \code{4042403020432421042434042432024020301342034240210140430402421342}\\
 & \code{0242014240424342414341404124234020414042403020401304302324212042}\\[2pt]
$30$ & \code{1012132120103242024143423212420421323032343132313031321314213230313210}\\
 & \code{212321202340323132024121321013123141302324341401312131424313431031323}\\[2pt]
$02$ & \code{0314323010401210143130321013010203040302303132304031201213124320432}\\
 & \code{303231203403020304014032303134303420341434030203432120213120401403}\\[2pt]
$13$ & \code{2321234312313031214121321243132120242343132342124340421232432310}\\
 & \code{1213234321242302321242341423204243412343012132423202343143402303}\\[2pt]
$20$ & \code{21323421434042142432421413121421024142432421014123404342434124}\\
 & \code{23424042414341404124234214043401413142413141320132141323134241}\\[2pt]
$31$ & \code{43014134241404301314340410403204014213101413414042010410120104103}\\
 & \code{0402403404140301034303101430102401314104034042143042043031324340}\\[2pt]
\bottomrule
\end{tabular}
\end{center}

\section*{AI assistance}
OpenAI's ChatGPT assisted with mathematical exploration, preparation of
the manuscript, and work on the Lean formalization. Both bounds were
checked mechanically in Lean~4.36.0; the frozen archive~\cite{archive}
describes how to reproduce the verification.

\end{document}